\documentclass{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amssymb,mathtools}
\usepackage{microtype,booktabs,array}
\DeclareMicrotypeSet[expansion]{bodytext}{encoding=T1,family=rm*}
\UseMicrotypeSet[expansion]{bodytext}
\usepackage{tikz}
\usepackage[unicode,hidelinks,bookmarksnumbered]{hyperref}
\hypersetup{
  pdftitle={Universal quantum computation with acyclic anyon models and the cost of exact gates},
  pdfauthor={Kachon Ng},
  pdfsubject={Measurement-assisted universality and sharp gate costs in dihedral quantum doubles},
  pdfkeywords={Acyclic anyon models, topological quantum computation, quantum doubles, dihedral groups, total charge, exact gate synthesis}
}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\numberwithin{equation}{section}

\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}
\newcommand{\Q}{\mathbb Q}
\newcommand{\ket}[1]{\lvert #1\rangle}
\newcommand{\bra}[1]{\langle #1\rvert}
\newcommand{\rot}[2]{\mathcal R_{#1}(#2)}
\newcommand{\doi}[2]{\href{https://doi.org/#1}{#2}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{\texttt{arXiv:#1}}}

\title[Universal computation with acyclic anyon models]{Universal quantum computation with acyclic anyon models
  and the cost of exact gates}
\author{Kachon Ng}
\email{kachonng.wjj@gmail.com}
\date{}
\subjclass[2020]{Primary 81P68. Secondary 18M20, 20F36}
\keywords{Acyclic anyon models, topological quantum computation,
quantum doubles, dihedral groups, total charge, exact gate synthesis}

\begin{document}

\begin{abstract}
Galindo, Rowell and Wang asked whether an acyclic anyon model can
become universal for quantum computation when braiding is supplemented
by total-charge measurements. We give an affirmative answer for
the untwisted quantum doubles of dihedral groups of order $2^a$,
$a\ge4$. We encode a qubit in four electric charges. Vacuum pair
creation, adjacent exchanges and adaptive measurements of the total
charge of adjacent pairs implement Hadamard, $T$ and controlled NOT
exactly for every possible sequence of outcomes. At order $32$ two
species of dimension two suffice, and a single winding supplies the
relative phase of $T$. We also determine the cost of exact gates in
this encoding. With four specified species, the minimum worst-case
number of operations is $\Theta(a)$ for Hadamard and for Toffoli
separately. A short braid on reflection fluxes gives the upper bound.
For the lower bound we use sparse linear congruences to control
interference along one possible sequence of outcomes.
\end{abstract}

\maketitle

\section{Introduction}

Can total-charge measurements make an acyclic anyon model universal
for quantum computation? Galindo, Rowell and Wang posed this question
in \cite[\S 1, p.~2 of the preprint]{GRW}. An anyon model is
\emph{acyclic} if the directed graph on nonvacuum simple objects,
with an edge $x\to y$ whenever $y$ occurs in $x\otimes x^*$,
has no cycles. All braid group representations arising from such a model have
finite image. Indeed, acyclic fusion categories are weakly
group-theoretical \cite[Corollary~3.5(1) of the preprint]{GRW}, so
the finite-image theorem of Green and Nikshych \cite[Theorem~7.2]{GN}
applies.

We answer the question affirmatively. The untwisted quantum double
of the dihedral group of order $32$ already suffices. The key is
to use a pair of magnetic fluxes as a probe. Measuring the total
charge of an electric particle and one flux reveals the product of
two signs while preserving coherence within each parity sector.
After a correction the probe carries a coherent copy of the electric
sign. We wind a second electric particle around the flux and then
erase the copy. This returns the probe to vacuum and leaves the
two electric particles with a phase determined by their parity.

The construction extends to an infinite family of acyclic models.
For both Hadamard and Toffoli, the optimal worst-case cost of exact
implementation grows logarithmically in the group order.

\subsection{Universal computation}\label{sec:model}
For $a\ge3$ put $m=2^{a-1}$, $h=m/2$ and $\zeta_j=e^{2\pi i/j}$.
Let
\[
  G=\langle r,s\mid r^m=s^2=1,\ srs=r^{-1}\rangle
\]
be the dihedral group of order $2^a$. We work on a disk in the
untwisted quantum double $\operatorname{Rep}D(G)$.
The pure electric charge $E$ has orthonormal basis
$E_z=\ket{z}$, $z=\pm1$, with
\[
   rE_z=\zeta_m^z E_z,\qquad sE_z=E_{-z}.
\]
Write $+,-$ for $+1,-1$ in kets. Four electric charges encode a
qubit with basis
\begin{equation}\label{eq:code}
  \ket{b_L}=v_b\otimes v_b,\qquad
  v_b=\frac{\ket{+,-}+(-1)^b\ket{-,+}}{\sqrt2},
  \qquad b\in\{0,1\}.
\end{equation}
Since $rv_b=v_b$ and $sv_b=(-1)^b v_b$, both codewords lie in the
vacuum space $\operatorname{Hom}(\mathbf 1,E^{\otimes 4})$. We use
disjoint blocks and denote the encoding isometry by $\iota$.

The elementary operations are as follows.
\begin{enumerate}
\item Exchange two adjacent particles in either direction.
\item Insert a normalized vacuum pair $x,x^*$ at a gap in the particle
list. Here $x$ is $E$ or one of the pure fluxes $R,F_0,F_1$ of
$r,s,rs$, respectively. A pure flux has trivial centralizer
representation.
\item Measure the total charge of two adjacent particles. Each outcome
is a simple label. The unnormalized state is obtained by orthogonal
projection onto its full isotypic summand, with both particles retained.
\end{enumerate}
This is the ideal projective charge measurement of
\cite[Eq.~(2.32) of the preprint]{BFN}. It yields no information
within the reported summand. We allow later operations to depend
on earlier outcomes. A gate is exact if each possible record implements
it up to a scalar and leaves the ancillas in an input-independent
state, as in \eqref{eq:terminal}.

\begin{theorem}[Universality]\label{thm:universal}
For every $a\ge4$, the acyclic anyon model $\operatorname{Rep}D(G)$
supports universal quantum computation with these operations.
One can initialize and read out the qubits of \eqref{eq:code} and
implement the Hadamard gate $H$, the phase gate
$T=\operatorname{diag}(1,\zeta_8)$, controlled NOT $(\mathrm{CNOT})$
and Toffoli exactly on every possible record. For $a\ge5$ the
two species $E$ and $R$ alone suffice.
\end{theorem}

Circuits over $H,T,\mathrm{CNOT}$ approximate arbitrary multiqubit
unitaries up to global phase \cite[\S 3]{Boykin}. Hadamard and
Toffoli also suffice with a real encoding \cite{Aharonov,Shi}.
Exactness in the theorem refers to the individual gates. At order
$32$ the proof uses only two-dimensional particles and appears in
Sections~\ref{sec:charges} and~\ref{sec:construction}.

\subsection{The cost of exact gates}\label{sec:costmodel}
We count one operation for each adjacent exchange, pair creation
or measurement. Classical processing is free.
A protocol is a finite tree in which the next operation may depend on
the preceding outcomes. For a terminal record $t$, let $K_t$ be the
composition of the elementary maps along $t$. Designate as output
blocks disjoint ordered four-tuples of electric particles, possibly
depending on $t$. Let $\Pi_t$ read the tensor indices in that data
order followed by the remaining particles in their physical order.
Any physical exchange still costs one operation.
For every input $\psi$ and every terminal record $t$, an exact
implementation of $U$ must satisfy
\begin{equation}\label{eq:terminal}
  \Pi_t K_t\iota\psi=c_t(\iota U\psi)\otimes\eta_t .
\end{equation}
Here $c_t$ is a scalar and $\eta_t$ a unit vector, both independent of
$\psi$. Each output block and the collection of remaining particles
must separately have vacuum charge. A record with $c_t=0$ has
probability zero for every input. No possible record may be discarded.

Let $\ell_U(a)$ be the minimum, over such protocols, of the greatest
number of elementary operations on a branch. Set $\ell_U(a)=\infty$
if no such protocol exists. Our two targets are
\[
 H=\frac1{\sqrt2}\begin{pmatrix}1&1\\1&-1\end{pmatrix},\qquad
 \mathrm{Tof}\ket{x,y,z}=\ket{x,y,z\oplus xy},
\]
where $\oplus$ denotes addition modulo two and
$\mathrm{CNOT}\ket{x,y}=\ket{x,x\oplus y}$.

\begin{theorem}[Sharp order of growth]\label{thm:cost}
For $a\ge4$ and $U\in\{H,\mathrm{Tof}\}$,
\[
     \frac{a-2}{26}-1\ \le\ \ell_U(a)\ \le\ C a
\]
for an absolute constant $C$. The protocols attaining
the upper bounds return the data to the original blocks and use
a bounded number of ancillary particles and measurements,
independently of $a$. A uniform classical
controller uses $O(a^2)$ bit operations per branch. At order eight,
$\ell_H(3)<\infty$ and $\ell_{\mathrm{Tof}}(3)=\infty$.
\end{theorem}

In particular, $\ell_U(a)=\Theta(a)=\Theta(\log |G|)$ for each
gate separately. Their maximum $L(a)$ has the same growth and
satisfies $L(3)=\infty$. The bounds hold also when the original
blocks are prescribed as outputs. Each reflection particle has
dimension $h$, so the bound on particle count allows growing
local dimension.

\subsection{Mochon's question and related work}
Mochon \cite[\S VIII]{Mochon} asked whether anyons associated with
nonabelian nilpotent groups can support universal quantum computation.
His analysis of flux conjugation led him to suggest storing the
data in electric charges and using magnetic charges to create or
measure entanglement \cite[\S V.B]{Mochon}. Theorem~\ref{thm:universal}
realizes this suggestion for dihedral $2$-groups of order at least
sixteen.

The choice of operations matters. Mochon \cite[\S II.E]{Mochon}
assumes access to calibrated flux pairs and electric vacuum pairs.
His fusion test consumes the pair and reports whether a particle
remains. Here we prepare vacuum pairs of specified species and
measure the simple label of the total charge, retaining both
particles. For instance, the two possible charges of an $E,R$ pair
are both nonvacuum. Distinguishing them gives the parity measurement
in Section~\ref{sec:construction}. Our examples therefore answer
Mochon's question affirmatively under the operations of
Section~\ref{sec:model}. Our argument leaves open whether his
original operations alone suffice for universality in these examples.

For the quantum double of $S_3$, Cui, Hong and Wang \cite{CHW}
obtained universality using projections that include a test for a
computational subspace. The group $S_3$ is not nilpotent. In the
dihedral setting, Warman and Sch\"afer-Nameki \cite{WS} construct
phase gates on triangular surface-code patches using a group
cocycle and boundary terms. At order eight, Manjunath, Mattei,
Tiwari and Ellison \cite[Eq.~(34)]{MMTE} obtain Toffoli up to
a swap of the controls by a transversal automorphism of a group
surface code. The obstruction in Theorem~\ref{thm:cost} concerns
the encoding \eqref{eq:code} and operations of Section~\ref{sec:model}.

\subsection{Outline of the proofs}
A winding acts on the two parity sectors by $e^{\pm 2\pi i/m}$.
At $m=16$ their ratio is $e^{i\pi/4}$, the relative phase of $T$.
For larger $m$ we can repeat the winding. At $m=8$ it gives twice
the required angle. In Section~\ref{sec:reflections} we halve
it by measuring two involutions and then remove an unobserved
orientation from the resulting rotation. Section~\ref{sec:eight}
treats $m=4$, where the charge measurements reduce to Pauli tests.

Direct repetition costs $m/16$ windings for $m\ge16$.
In Section~\ref{sec:short} we use a braid on three reflection
fluxes to produce the same phase in $O(\log m)$ exchanges.
A single measurement can already create large differences of
reflection exponents, so a bound on braid length alone would
give no converse. In Section~\ref{sec:lower} we select one record
on which a short protocol cannot produce the relative signs
required by either gate. The proof that this record has positive
probability is the main step of the lower bound.
Appendix~\ref{sec:search} gives an algorithm for the exact integer
minima.

\section{The dihedral double and its charge sectors}\label{sec:charges}

We use the graded model of the untwisted double. A representation is a
$G$-graded space $V=\bigoplus_{g\in G}V_g$ with a $G$-action satisfying
$uV_g=V_{ugu^{-1}}$. On a tensor product the grades multiply in order
and the group acts diagonally. In the dual, grades
are inverted and the action is contragredient. The vacuum space
consists of the invariant vectors of grade $1$. We use the convention of
\cite[\S\,3, (3.1)]{Kirillov}. For $v_g\in V_g$ the positive exchange
and its inverse act by
\[
 v_g\otimes w\longmapsto (gw)\otimes v_g,\qquad
 w\otimes v_g\longmapsto v_g\otimes(g^{-1}w).
\]
Thus an electric particle can pass either way by a plain swap if we
choose the exchange in which its own grade acts.

To find the charge projectors on a pair, fix its product grade $g$.
The fiber of that grade carries the diagonal action of $C_G(g)$.
Any centralizer submodule of the fiber determines a graded submodule
on the conjugacy class of $g$ by taking its translates. This is
well defined since two elements carrying $g$ to the same grade differ
on the right by a centralizer element. Conversely, a submodule on that
class is determined by its fiber at $g$. The support of a simple
object is one conjugacy class, since each class in the support
furnishes a submodule. Thus a simple label specifies a conjugacy
class and an irreducible representation of its centralizer.
The full charge projector is the sum over the class of the
translates of the corresponding isotypic projector on one fiber.

\subsection{Acyclicity}
An untwisted finite-group double is acyclic exactly when the
group is nilpotent \cite[Corollary~3.4(2) of the preprint]{GRW}.
This applies to $G$, a finite $2$-group. In fact, even its pure
braid group images are $2$-groups
\cite[Theorems~4.2 and~4.5]{ERW}. Here is a direct proof of
acyclicity that also covers species outside our allowed list.

If a simple object $x$ has support $C$, the grades of $x\otimes x^*$
lie in $CC^{-1}$. For a reflection class these products are rotations.
For a rotation class $\{r^j,r^{-j}\}$ the only possible products are
$1,r^{2j},r^{-2j}$. Since $m$ is a power of two, repeatedly passing
to a simple constituent of $x\otimes x^*$ leads to grade $1$.
From then on the simple objects are ordinary irreducible
representations. By Schur's lemma the center acts by scalars on
each such representation and hence trivially on its tensor product
with its dual. Each step therefore passes to the quotient of the
current group by its center. Every nontrivial finite $2$-group has
nontrivial center by the class equation, so the process reaches
the vacuum. This proves acyclicity for every $a\ge3$.

\subsection{Particles and vacuum pairs}
Write $R$ for the pure flux of $r$ and $F_c$ for that of $r^cs$,
$c\in\{0,1\}$. Use signs $z=\pm1$ on $E,R$ and coordinates
$x\in\Z/h\Z$ on $F_c$, with $k=c+2x$ modulo $m$. The following
orthonormal bases realize the four species. The flux actions are
conjugations of the grades since the centralizer representations are
trivial.
\[
\begin{array}{cccc}
\toprule
v & \text{Grade} & rv & sv\\
\midrule
E_z & 1 & \zeta_m^z E_z & E_{-z}\\
R_z & r^z & R_z & R_{-z}\\
(F_c)_x & r^ks & (F_c)_{x+1} & (F_c)_{-x-c}\\
\bottomrule
\end{array}
\]
Each species is self-dual. We identify duals by pairing inverse grades
for fluxes and opposite rotation weights for electric charges. The
normalized vacuum pairs, called cups below, are then
\[
 2^{-1/2}\sum_{z=\pm1} A_z\otimes A_{-z}\quad(A=E,R),
 \qquad h^{-1/2}\sum_x (F_c)_x\otimes(F_c)_x .
\]
Each has grade $1$ and is fixed by both $r$ and $s$. All elementary
maps are intertwiners, so they preserve the vacuum condition. We may
therefore compute on basis vectors of the ambient tensor product,
even though individual basis vectors need not be vacuum vectors.

\subsection{Electric charges and rotation fluxes}\label{sec:parities}
On $E,E$ and $R,R$ the opposite signs have grade $1$ and trivial
rotation action. The two outcomes there are the eigenspaces of $s$,
the simultaneous flip, with projectors $(I\pm s)/2$ on this sector.
For $m\ge8$ the like signs give one further simple summand in each
case. On $E,E$ the weights $2,-2$ are distinct and exchanged by $s$.
On $R,R$ the grades $r^2,r^{-2}$ are distinct and conjugate, with
trivial rotation character. At $m=4$ the like signs instead have a
common central grade and a common rotation character in each case,
so they too split by $s$.

For $E_z,R_w$ in either order the grade is $r^w$ with centralizer
$\langle r\rangle$. Transport from $r^{-1}$ to $r$ by $s$ inverts the
rotation character. The character at $r$ therefore has weight $zw$,
and the measurement reads precisely this product. Its projectors
in the indicated order are
\begin{equation}\label{eq:er}
  P_\epsilon(E_z\otimes R_w)
    =\frac{1+\epsilon zw}{2}\,E_z\otimes R_w,
  \qquad \epsilon\in\{1,-1\}.
\end{equation}
Both outcomes have flux class $\{r,r^{-1}\}$ and are distinguished
by the rotation character. A test for vacuum would give the same
answer on the two summands. Within each summand the two sign
assignments remain coherent.

\section{Universal computation with two particle species}\label{sec:construction}

We prove Theorem~\ref{thm:universal} for $a\ge5$ using only the
electric charge $E$ and the rotation flux $R$. The proof separates
the operations requiring a $\pi/4$ rotation from the one requiring
$\pi/8$. The former will also work at order sixteen. All calculations
take place in two-dimensional registers.

\subsection{Parity and winding}
A \emph{register} consists of two particles of species $E$ or two
of species $R$, restricted to the opposite-sign subspace. Its basis is
\[
  \ket{0}=\ket{+,-},\qquad \ket{1}=\ket{-,+}.
\]
We take $Z\ket{u}=(-1)^u\ket{u}$,
$X\ket{u}=\ket{1-u}$ and $Y=iXZ$, and let
$\ket{\pm}_X=(\ket{0}\pm\ket{1})/\sqrt2$.
The eigenvalue of $Z$ is the first sign. Since the particles
exchange by a plain swap within either species, exchanging the
pair acts as $X$. The cup is $\ket{+}_X$. By
Section~\ref{sec:parities} measuring the charge of a register reads $X$,
and measuring the first particles of an electric register $j$ and a
rotation register $R$ reads $Z_jZ_R$. We may bring an electric
particle to the required position by plain swaps and reverse the
route after the operation.

A logical block consists of two electric registers. Since $Xv_b=(-1)^b v_b$
and $Zv_b=v_{1-b}$, the logical Pauli operators are
\[
  Z_L=X_1,\qquad X_L=Z_1Z_2 .
\]
These identities hold on the code. Our intermediate calculations
will hold on the full tensor product of the register spaces, with
arbitrary spectators. In particular, individual registers can
carry charge.

For a Hermitian involution $P$ write $\rot{P}{\theta}=\exp(i\theta P)$.
Consider the coupling
\[
     \Phi_j(\theta)=\rot{Z_jZ_R}{\theta}.
\]
One positive double exchange of the first particles implements
$\Phi_j(2\pi/m)$. Indeed, on first signs $y,z$ it acts by
\begin{equation}\label{eq:winding}
     E_y\otimes R_z\longmapsto
        \zeta_m^{yz} E_y\otimes R_z .
\end{equation}
One crossing uses the trivial electric grade and the other uses
$r^z$. At order $32$ this is $\Phi_j(\pi/8)$. Its square gives
$\Phi_j(\pi/4)$ and its fourth power gives $\Phi_j(\pi/2)=iZ_jZ_R$.
For general $m\ge8$, the $\pi/4$ and $\pi/2$ couplings take $m/8$
and $m/4$ windings, respectively. For $m\ge16$, the $\pi/8$
coupling takes $m/16$. Section~\ref{sec:short} replaces these
winding sequences by shorter braids.

\subsection{Using a rotation flux as a probe}
The parity measurement \eqref{eq:er} lets us copy one sign coherently
into a probe. The operation between copying and erasing determines
the axis of the resulting rotation.

\begin{lemma}\label{lem:register}
Suppose $m\ge8$. Using $\Phi_j(\pi/4)$ and its powers we can
implement $\rot{X_j}{\pm\pi/4}$ on an electric register.
Given also $\Phi_k(\theta)$, we can implement
$\rot{Z_jZ_k}{\theta}$ on two distinct electric registers.
Each implementation uses one rotation cup and a bounded number of
couplings, measurements and swaps in a fixed set of registers.
Every record gives a scalar multiple of the desired unitary and
returns the probe to its cup.
\end{lemma}

\begin{proof}
Adjoin a rotation register $R$ in $\ket{+}_X$. Measure $P=Z_jZ_R$
and apply $X_R^b$ for outcome $(-1)^b$. Either record gives
$2^{-1/2}\Gamma$, where
\[
    \Gamma\ket{u}_j=\ket{u}_j\ket{u}_R .
\]
Indeed, the measurement selects the term $\ket{u\oplus b}_R$ of
the cup and the correction changes it to $\ket{u}_R$.

To erase the copy, measure $X_R$ and apply $(iP)^d$ on outcome
$(-1)^d$. Write $Q_d=(I+(-1)^d X_R)/2$. Projection alone gives
$Q_d\Gamma\psi=2^{-1/2}Z_j^d\psi\otimes\ket{(-1)^d}_X$,
and the correction gives
\begin{equation}\label{eq:erase}
    (iP)^d Q_d\Gamma\psi
      =2^{-1/2}i^d\psi\otimes\ket{+}_X .
\end{equation}
Here $(iP)^d$ is available from $\Phi_j(\pi/4)$.

Between copying and erasing, apply $\Phi_k(\theta)$.
The relation $Z_R\Gamma=\Gamma Z_j$ gives
$\Phi_k(\theta)\Gamma=\Gamma\rot{Z_jZ_k}{\theta}$. Thus the map
on the electric registers for record $(b,d)$ is
\[
      \frac{i^d}{2}\rot{Z_jZ_k}{\theta}.
\]

For a rotation about $X_j$, change the intervening operation.
After copying, measure $X_j$ with outcome $q=\pm1$ and apply
$\Phi_j(\pi/4)$. Since $P\Gamma=\Gamma$ and $PX_j=-X_jP$,
\[
  \Phi_j(\pi/4)\frac{I+qX_j}{2}\Gamma
  =\frac{\zeta_8 I+q\zeta_8^{-1}X_j}{2}\Gamma
  =\frac{\zeta_8}{\sqrt2}\rot{X_j}{-q\pi/4}\Gamma .
\]
Now perform the same erasure. The rotation commutes with $Q_d$,
and passing it through $(iP)^d$ multiplies its angle by $(-1)^d$.
Using \eqref{eq:erase} and restoring the copying scalar, we obtain
\[
    \psi\longmapsto
    \frac{\zeta_8 i^d}{2\sqrt2}
       \rot{X_j}{-q(-1)^d\pi/4}\psi\otimes\ket{+}_X .
\]
Either sign can be prescribed by appending $X_j$ when needed, since
$X_j\rot{X_j}{\pm\pi/4}=\pm i\rot{X_j}{\mp\pi/4}$.
\end{proof}

\subsection{Logical gates}
We first construct $H$ and $\mathrm{CNOT}$ using only couplings at
multiples of $\pi/4$. By Lemma~\ref{lem:register} we have the three
factors in
\[
  \rot{Z_L}{\pi/4}\rot{X_L}{\pi/4}\rot{Z_L}{\pi/4}=iH_L .
\]
For the entangling gate let $A=(1,2)$ and $B=(3,4)$ be logical
blocks, where the numbers refer to electric registers. Write
$Z_A$ for logical $Z$ on $A$ and $X_B$ for logical $X$ on $B$.
Put
\[
    V=\rot{Z_1Z_3}{\pi/4}\rot{Z_1Z_4}{-\pi/4}.
\]
The factors commute, so $V^2=(iZ_1Z_3)(-iZ_1Z_4)=Z_3Z_4$.
Since $X_1VX_1=V^\dagger$, we have
\[
    VX_1V^\dagger=V^2X_1=X_1Z_3Z_4 .
\]
The last operator restricts to $Z_AX_B$ on the code. Conjugating
$\rot{X_1}{\pi/4}$ by $V$ therefore supplies the last factor in
\begin{equation}\label{eq:cnot}
   \mathrm{CNOT}_{A\to B}
   =e^{i\pi/4}\rot{Z_A}{-\pi/4}\rot{X_B}{-\pi/4}
       \rot{Z_AX_B}{\pi/4}.
\end{equation}
Indeed, the right side of \eqref{eq:cnot} acts as $I$ for $Z_A=1$
and as $X_B$ for $Z_A=-1$.
Although $V$ can take the pair of blocks out of the code, it
preserves the register spaces. Lemma~\ref{lem:register} applies
there, including to the opposite rotations used for $V^\dagger$.

It remains to obtain $\rot{Z_L}{\pi/8}$. For $m\ge16$ use
$\Phi_2(\pi/8)$ in Lemma~\ref{lem:register} and conjugate the
result by $H_L$ to get
\[
   H_L\rot{Z_1Z_2}{\pi/8}H_L
     =H_L\rot{X_L}{\pi/8}H_L=\rot{Z_L}{\pi/8}
\]
on the code. Appending $\rot{Z_L}{-\pi/4}$ gives the inverse.
This implements $T_L$ and $T_L^\dagger$ up to phase, since
$T_L=e^{i\pi/8}\rot{Z_L}{-\pi/8}$.

For bits $x,y,z$ the integer identity
\[
  \begin{aligned}
    4xyz={}&x+y+z+(x\oplus y\oplus z)\\
            &-(x\oplus y)-(x\oplus z)-(y\oplus z)
  \end{aligned}
\]
follows from $x\oplus y=x+y-2xy$. Compute each parity into one of
its participating bits by $\mathrm{CNOT}$ gates, apply $T_L$ for a
positive coefficient or $T_L^\dagger$ for a negative one, and undo
the parity computation. The seven phase gates and ten
$\mathrm{CNOT}$ gates give the phase $\zeta_8^{4xyz}=(-1)^{xyz}$.
Conjugating this diagonal gate by Hadamard on the third bit gives
$\mathrm{Tof}$.

\subsection{From the gates to universal computation}\label{sec:compose}
Two electric cups prepare $\ket{0_L}$. Measuring the charge of
the first pair reads the logical bit $b$ in \eqref{eq:code}, since
$v_b$ has $X$ eigenvalue $(-1)^b$. Thus preparation and readout
use the same operations as the gates.

All the identities above hold after tensoring with the identity
on any spectator space. Each completed gate preserves the code of
each output block. The probes return to their cups, and the
scalars on a fixed record multiply even when the input blocks are
entangled. Restoring the electric particles to their positions
therefore gives \eqref{eq:terminal} on the original blocks.
Used probes can remain on the disk. After $N$ gates on $k$ blocks
there are $O(k+N)$ particles. Gathering the data for the next
gate and returning them by plain electric swaps costs $O(k+N)$
extra exchanges.

For each fixed $m\ge16$, a circuit of $N$ gates over
$H,T,\mathrm{CNOT}$ thus has an exact implementation with polynomial
overhead. Universality follows from \cite[\S 3]{Boykin}. This proves
Theorem~\ref{thm:universal} for $a\ge5$ and answers the existence
question of Galindo, Rowell and Wang already at $a=5$. For $a=4$
we have constructed $H$ and $\mathrm{CNOT}$. Only the logical
rotation $\rot{Z_L}{\pi/8}$ remains.

\section{Reflection fluxes and universality at order sixteen}\label{sec:reflections}

At order sixteen the basic winding gives the angle $\pi/4$.
We halve this angle using two vacuum pairs of reflection fluxes.
We first derive the charge projectors for all $m$, since the same
formulas will also enter the cost analysis.

\subsection{Charge measurements with one reflection}
For a reflection paired with $E$ or $R$ the product grade $g$ is a
reflection. Its class is fixed by the species. Its centralizer is
$\langle r^h,g\rangle$, with $r^h$ acting as $-I$ for $E$ and $I$ for
$R$. The projectors on the fiber are $(I\pm \rho(g))/2$, where $\rho(g)$
is the diagonal action of $g$. The sign is consistent across fibers
since transport conjugates the representative reflection to $g$ itself.
For $E,F_c$ in either order, $\rho(g)$ fixes $x$ and acts on $E$ by
\begin{equation}\label{eq:mk}
 M(k)\ket{z}=\zeta_m^{-kz}\ket{-z}.
\end{equation}
A double exchange of these particles implements this same involution.
For $R_z,(F_c)_x$ the exponent of the product reflection is $k+z$,
and in reverse order it is $k-z$. Conjugating $r^ks$ by $r^js$
replaces $k$ by $2j-k$. Thus $\rho(g)$ sends $(z,x)$ to $(-z,x+z)$
in the first order and to $(-z,x-z)$ in the second.

\subsection{Charge measurements with two reflections}
For $F_{c_i},F_{c_j}$ the product grade is $r^d$, where
$d=k_i-k_j$ modulo $m$. Let $D_d$ project onto this exact difference.
Simultaneous translation $U_\ell$ of both coordinates by $\ell$
commutes with $D_d$. Since $r$ acts by $U_1$, its projector for
eigenvalue $\zeta_h^{-q}$ is
\[
 S_q=\frac1h\sum_{\ell\in\Z/h\Z}\zeta_h^{q\ell}U_\ell ,
 \qquad q\in\Z/h\Z .
\]
For each allowed $d$, the shift $U_1$ cycles through all $h$ basis
vectors of the fiber. Thus $D_dS_q$ has rank one for each $q$.
Conjugation by $s$ negates $d$ and $q$ together. The full charge
projectors are
\begin{equation}\label{eq:ff}
 \begin{cases}
 D_dS_q+D_{-d}S_{-q}, & d\ne-d,\\
 D_d(S_q+S_{-q}), & d=-d,\quad q\ne-q,\\
 D_dS_q, & d=-d,\quad q=-q .
 \end{cases}
\end{equation}
Here $d$ has parity $c_i-c_j$, and equalities for $d,q$ are taken
modulo $m,h$, respectively.

Indeed, for $d\ne-d$ the centralizer is $\langle r\rangle$, so one
must include the transported character at the other grade. For
$d=0,h$ the centralizer is $G$ and $c_i=c_j=c$. In this case set
$b=d/2$ in $\Z/h\Z$, so $b=-b$. The rotation eigenlines on the
fiber have unit vectors
\[
 f_q=h^{-1/2}\sum_x\zeta_h^{qx}\ket{x,x-b},
 \qquad s f_q=\zeta_h^{-qc} f_{-q}.
\]
Two distinct lines indexed by $q,-q$ span an irreducible representation
since $s$ interchanges them. When $q=-q$, the reflection eigenvalue
is already forced to be $\zeta_h^{-qc}$. This proves the last two
cases of \eqref{eq:ff}.

The two orientations in the first line of \eqref{eq:ff} occur in
one outcome. Measuring the charge therefore preserves coherence
between them. We will use this fact twice, first to halve an angle
and later to analyze the interference between different terms of a
single record.

\subsection{Halving the angle}
We factor a winding into two involutions, each of which reverses
one electric sign. Measuring both involutions and testing whether
the sign has returned produces a coherent sum of the identity and
the winding. The other outcome of the sign test admits a correction.

\begin{lemma}\label{lem:half}
For $m=8$ one can implement $\rot{X_i}{\pi/8}$ on an electric
register $i$ in a bounded number of operations. On every record the
ancillas factor out in a vacuum state, with a scalar independent of
the input.
\end{lemma}

\begin{proof}
Create two vacuum pairs in the order $F_0,F_0,F_1,F_1$ and measure
the charge of the middle pair. Write $k_1,k_2$ for the exponents of
the middle reflections in that order. Their difference is odd, so
by \eqref{eq:ff} the outcome specifies an integer $D\in\{1,3\}$ with
\[
  k_2-k_1=D\delta\pmod 8,\qquad \delta\in\{1,-1\}.
\]
The full label includes the rotation character information in
\eqref{eq:ff}. We use only $D$ in choosing the subsequent operations.
The two orientations $\delta$ remain coherent. Each possible projector
has rank two, one dimension for each orientation. Since the reduced
state of the middle pair was $I/16$, each label has probability $1/8$.
The four reflections still have total charge vacuum, as the projector
is an intertwiner.

On the span of reflection basis vectors with these two differences
let $\Delta$ be diagonal with entries $\delta$. Define
\[
  P=Z_i\Delta,\qquad Q=X_i .
\]
These are anticommuting involutions. All further operations involving
the reflections preserve their individual basis labels, so we may
calculate component by component. Let $M_j=M(k_j)$ act on the first
electric particle of register $i$ as in \eqref{eq:mk}. A double
exchange realizes $M_j$. On a first sign $y$ the product $M_2M_1$
has phase $\zeta_8^{(k_2-k_1)y}$, whence on the register
\[
  C=M_2M_1=\rot{P}{\pi D/4},\qquad C^D=\rot{P}{\pi/4}.
\]
The second identity uses $D^2\equiv 1\pmod 8$.

Copy $y$ coherently into a fresh rotation register by the parity
measurement and correction of Lemma~\ref{lem:register}. Write
$\Gamma$ for the copying isometry of that proof. Denote by
$\Pi_+,\Pi_-$ the projectors for agreement and disagreement of the
first electric and rotation signs. The state now lies in the range
of $\Pi_+$. Measure the charge of the first electric particle with
reflection $1$, then with reflection $2$. For the successive results
$p_1,p_2\in\{1,-1\}$ the ordered product of projectors is
\[
  K=\tfrac14(I+p_2M_2)(I+p_1M_1).
\]
During these tests the two signs in register $i$ need not be
opposite. Measure the electric--rotation parity again. On
disagreement apply $M_2$ by a double exchange. Since $M_2$ reverses
the tested electric sign and $M_2K=p_2K$, we have
\[
  M_2\Pi_-K\Pi_+=\Pi_+ M_2 K\Pi_+=p_2\Pi_+K\Pi_+ .
\]
Thus it suffices to evaluate the agreement branch.

In $\Pi_+K\Pi_+$ the terms with exactly one flip vanish. Both
electric signs are restored and the copy remains matched. Thus
$\Pi_+ K\Gamma=\Gamma(I+\epsilon C)/4$ for $\epsilon=p_1p_2$.
Putting $t=\pi D/8$ gives
\[
  \frac{I+\epsilon C}{4}
  =
  \begin{cases}
    \tfrac12\cos(t)\,\rot{P}{t},&\epsilon=1,\\[2pt]
    -\tfrac{i}{2}\sin(t)\,P\rot{P}{t},&\epsilon=-1 .
  \end{cases}
\]
Indeed $C=\rot{P}{2t}$ and $P^2=I$. For $\epsilon=-1$ apply
$C^2=i^D P$ to cancel the extra $P$. Both trigonometric factors are
nonzero. Erase the copy and reset the rotation register as in
Lemma~\ref{lem:register}. This gives $\rot{P}{t}$ with a branch
scalar independent of $y$, $\delta$ and the individual reflection
coordinates.

We now remove the orientation from the axis of rotation. For
anticommuting involutions $A,B$, expansion of the exponentials gives
\[
  \rot{A}{\pi/4} B \rot{A}{-\pi/4}=iAB .
\]
Set $J=\rot{P}{\pi/4}\rot{Q}{\pi/4}$. Conjugation first by the
$Q$ factor sends $P$ to $iQP$, and conjugation by the $P$ factor
then gives $-PQP=Q$. Both factors and their inverses are available
by the formula for $C^D$ and Lemma~\ref{lem:register}.

After the initial middle-pair measurement, apply $J^\dagger$ before
copying the sign, perform the corrected procedure through erasure,
and then apply $J$. The resulting operator on each component is
$J\rot{P}{t}J^\dagger=\rot{X_i}{\pi D/8}$ up to the same branch
scalar. If $D=3$, append $\rot{X_i}{-\pi/4}$. The final operator
is therefore $\rot{X_i}{\pi/8}$ on both orientations.

The four reflections factor out in exactly the vacuum state prepared
by the middle-pair measurement. For each test or winding the electric
wire can reach the required neighbor by plain swaps and return by the
reverse route. This leaves the reflection labels in place throughout
and costs a bounded number of exchanges.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:universal}]
On the first register of a block, Lemma~\ref{lem:half} gives
$\rot{X_1}{\pi/8}=\rot{Z_L}{\pi/8}$ on the code. The construction
of $T$ and Toffoli in Section~\ref{sec:construction} now applies
at $m=8$. Each use of the lemma leaves four reflection particles
in a joint vacuum state independent of the input. No subsequent
gate has to act on them. Thus the initialization, readout and
composition argument of Section~\ref{sec:compose} applies unchanged.
\end{proof}

\section{The obstruction at order eight}\label{sec:eight}

We turn to the exceptional case of Theorem~\ref{thm:cost}.
At order eight the four allowed species have dimension two,
and every elementary operation preserves stabilizer states on
their basis bits. In the encoding \eqref{eq:code} this excludes
Toffoli. We give a separate construction of Hadamard.

Suppose $a=3$, so $m=4$ and $h=2$. Each particle carries a single
basis bit, with $0$ denoting sign $+1$ or coordinate $x=0$. In this
section numerical subscripts on Paulis refer to individual particles.
We write $XX=X\otimes X$ and similarly for other two-particle operators.

The actions of $(r,s)$ on $E,R,F_c$ are respectively
$(iZ,X),(I,X),(X,X^c)$. In a positive exchange an $R_z$ control
acts on $E,R,F_{c'}$ by $izZ,I,X$, respectively. A control
$(F_c)_x$ acts on the same three targets by
$(-1)^x(iZ)^c X,X,X^{c+c'}$, respectively. The signs depending on
the control act as $Z$ on that bit. Thus every exchange is a product
of Paulis followed by a swap, up to phase. Exchanges and their
inverses are Clifford, and all vacuum pairs are Bell states.

The complete charge outcomes are the joint eigenspaces in the
following table, in either order of the particles.
\[
\begin{array}{ll}
\toprule
\text{Pair} & \text{Commuting observables}\\
\midrule
E,E       & -ZZ,\ XX\\
R,R       & ZZ,\ XX\\
E,R       & ZZ\\
E,F_c     & i^c Z_E^c X_E Z_F\\
R,F_c     & XX\\
F_c,F_c   & ZZ,\ XX\\
F_0,F_1   & XX\\
\bottomrule
\end{array}
\]
Indeed, on $E,E$ the diagonal actions of $r,s$ are $-ZZ,XX$.
For $R,R$ the grade is central and determined by $ZZ$, and $s$
acts by $XX$. The mixed pairs involving $E$ or $R$ follow from
Sections~\ref{sec:charges} and~\ref{sec:reflections}, since
$x+z=x-z=x+1$ modulo two.
For $F_c,F_c$ the central grade is determined by $ZZ$, and $s$
acts by $(XX)^c$. For $F_0,F_1$ the two grades are conjugate and
both rotation characters are self-inverse. Hence \eqref{eq:ff}
gives just the eigenspaces of $XX$. Each charge projector is thus a
product of commuting Pauli projectors.

\begin{proposition}\label{prop:eight-toffoli}
One has $\ell_{\mathrm{Tof}}(3)=\infty$.
\end{proposition}

\begin{proof}
We recall the needed facts about stabilizer states \cite{AG}.
A Clifford operator normalizes the Pauli group. On $w$ bits a pure
stabilizer state is specified by $w$ commuting signed Paulis that
fix it and are independent modulo phases. Their common $+1$ eigenspace is
one-dimensional, since its projector is the average of the $2^w$
stabilizers and only the identity has nonzero trace. Clifford
operations conjugate the generators, and adjoining Bell pairs
appends their generators. To measure a Pauli that anticommutes with a generator, multiply every
other anticommuting generator by that one, then replace it by the
measured Pauli with the observed sign. The new generator is
independent of those retained since it anticommutes with the one
removed. These generators fix the
projected state. A Pauli commuting with all
generators acts by a scalar on their one-dimensional common fixed
space. By the table, every nonzero record therefore preserves the
stabilizer property.

The computational support of a pure stabilizer state is affine over
$\F_2$. Indeed, the translations of basis strings induced by its
stabilizer group form a subspace $W\subseteq\F_2^w$. The kernel of
the translation map consists of diagonal stabilizers. Their binary
$Z$ vectors lie in $W^\perp$ by commutativity and span it by the
dimension count $w-\dim W$. Their eigenvalue constraints restrict
the support to one coset of $W$. Invariance under every translation
in $W$ gives the entire coset.

There is a Clifford change of basis decoding a block. On each pair
apply $\mathrm{CNOT}$ from the first bit to the second and then $H$
on the first. This takes $v_b$ to $\ket{b,1}$. A further
$\mathrm{CNOT}$ clears the second copy of $b$. Thus the encoded
input with logical coordinates $\ket{+}_X\ket{+}_X\ket{0}$ is
a stabilizer state. Choose a nonzero terminal record $t$, which
exists by completeness of the measurements. The permutation $\Pi_t$
is Clifford, so the state remains a stabilizer state after we reorder
and decode the three output blocks. For Toffoli, \eqref{eq:terminal}
would force the projection of the support onto the three data bits
to be
\[
   \{000,010,100,111\}.
\]
A coordinate projection of an affine set is affine. This set contains
zero and omits $010+100$, a contradiction.
\end{proof}

\begin{proposition}\label{prop:eight-hadamard}
One has $\ell_H(3)<\infty$.
\end{proposition}

\begin{proof}
We first implement the two-outcome measurement of $D_iD_j$ on two
electric bits for $D\in\{X,Y,Z\}$. Use a fresh vacuum pair $B$ of
species $F_0,F_1,R$, respectively. In its fixed parity sector put
$Z_B=Z$ on its first particle and $X_B=XX$ on the pair. The probe
starts in the $+1$ eigenstate $\ket{+}_B$ of $X_B$, and we set
$\ket{-}_B=Z_B\ket{+}_B$.

Measure $D_iZ_B$ and $D_jZ_B$ using the first probe particle, with
outcomes $u,v\in\{\pm1\}$. The table gives precisely these tests
after reversing the sign for $Y$, since $iZX=-Y$. A positive double
exchange of bit $i$ with that particle acts by $\lambda_D D_i Z_B$,
where $(\lambda_X,\lambda_Y,\lambda_Z)=(1,-1,i)$. Electric swaps
suffice for routing.

Write $P=(I+uvD_iD_j)/2$. On an electric input $\ket{\phi}$ the
two projectors give the unnormalized state
\[
  \tfrac12 P\ket{\phi}\otimes\ket{+}_B
  +\tfrac{u}{2} D_i P\ket{\phi}\otimes\ket{-}_B .
\]
The parity of the probe pair has stayed fixed, so its charge
measurement reads $X_B$. On the negative result perform the double
exchange with bit $i$. The probe returns to vacuum in both cases,
and the electric map is $P/2$ or $u\lambda_D P/2$. Two double
exchanges with the same probe particle, one for each electric bit,
also give the unitary $D_iD_j$ up to phase.

The four-electric-particle vacuum space is the joint $+1$ sector
of $X^{\otimes4}$ and $Z^{\otimes4}$, of dimension four. Define
data and auxiliary Paulis on it by
\[
\begin{aligned}
 Z_{\mathrm d}&=X_1X_2, & X_{\mathrm d}&=Z_1Z_3,\\
 Z_{\mathrm a}&=-Z_1Z_2, & X_{\mathrm a}&=X_1X_3 .
\end{aligned}
\]
They commute across coordinates and anticommute within each
coordinate. Directly from $v_b$, their ordinary two-bit basis is
$\ket{b,0}=\ket{b_L}$ and $\ket{b,1}=X_{\mathrm a}\ket{b_L}$.

Use three fresh probes to measure, in order,
\[
 X_{\mathrm a}Z_{\mathrm d}=X_2X_3,\qquad
 X_{\mathrm a}X_{\mathrm d}=-Y_1Y_3,\qquad
 Z_{\mathrm a}=-Z_1Z_2 ,
\]
with results $p,q,f$. If $f=-1$, reset the auxiliary bit with
$X_{\mathrm a}$. Expanding the first two projectors on an input
with auxiliary bit zero gives the following data maps $K_f$, apart
from the probe scalars. The last two columns give corrections acting
on the left.
\[
\begin{array}{c@{\quad}c@{\qquad}cc}
\toprule
 f & 4K_f & pq=+1 & pq=-1\\
\midrule
 +1 & I+pqX_{\mathrm d}Z_{\mathrm d} &
       X_{\mathrm d} & Z_{\mathrm d}\\
 -1 & pZ_{\mathrm d}+qX_{\mathrm d} &
       I & X_{\mathrm d}Z_{\mathrm d}\\
\bottomrule
\end{array}
\]
With the probe scalars and the global phases of the Pauli corrections
suppressed, the corrected map is $H/(2\sqrt2)$ for $f=+1$ and
$pH/(2\sqrt2)$ for $f=-1$, since
$H=(X_{\mathrm d}+Z_{\mathrm d})/\sqrt2$ on the data bit.
All corrections are products of available two-particle Paulis.
The block is back in the code and every probe is in vacuum.
\end{proof}

This proves the assertions of Theorem~\ref{thm:cost} at $a=3$.
The argument uses the Pauli description of the specified operations
and the Clifford decoding of \eqref{eq:code}. It makes no assertion
about other encodings or additional operations.

\section{Logarithmic cost by braiding reflections}\label{sec:short}

We now prove the upper bound of Theorem~\ref{thm:cost} for
$a\ge4$. When $a\ge5$, each $\Phi_j(\pi/8)$ in
Section~\ref{sec:construction} costs $m/16$ windings by direct
repetition. Since $(r^ks)(r^{k'}s)=r^{k-k'}$, we can prescribe
the phase of a single winding around two reflections by arranging
their difference of exponents. This difference must carry the
sign of the rotation register, coherently for all initial fluxes.

\begin{lemma}\label{lem:phase}
For $m\ge32$ the coupling $\Phi_j(\pi/8)$ can be implemented by
$O(a)$ adjacent exchanges using three auxiliary $F_0$ cups. The
braid restores all three cups.
\end{lemma}

\begin{proof}
Let $y,z$ be the first signs of the electric and rotation registers,
respectively. We prepare the grade $r^{zm/16}$ on a pair of
reflections, wind $E_y$ around the pair, and undo the preparation.
Conjugating a small translation of reflection exponents by a braid
on three reflections gives translations of exponentially growing
size.

Use three cups of species $F_0$. Number the reflection \emph{positions}
in the order
\[
  F^{(-)},\ F^{(0)},\ R_z,\ F^{(1)},\ F^{(2)},\ F^{(3)},\ F^{(4)}.
\]
The other rotation particle lies to the right of this list. The cups
occupy $(-,0)$, $(1,2)$ and $(3,4)$. To move a cup across a neighbor use two positive
crossings to move right or two negative crossings to move left.
The actions on the neighbor cancel because the grades are inverse.
Placement and its reversal cost a bounded number of exchanges on
this fixed set of registers.

Write $k_j$ for the exponent at position $j$, so the grade is
$r^{k_j}s$. Conjugation of this reflection by $r^z$ adds $2z$ to
its exponent, and conjugation by a reflection inverts $r^z$.
Writing $k$ for a reflection exponent, the updates under two positive
crossings in the restored order are
\[
  (z,k)\longmapsto(-z,k+2z),\qquad
  (k,z)\longmapsto(k-2z,-z).
\]
\begin{figure}[bt]
\centering
\begin{tikzpicture}[x=1.44cm,y=-.69cm,font=\small,
    flux/.style={draw=black!73,line width=.72pt},
    active/.style={draw=black,line width=1.2pt}]
  \newcommand{\braidrow}[4]{%
    \draw[flux] ({2-2*#2},#1) -- ({2-2*#2},{#1+1});
    \draw[#4] ({#2+1},#1) .. controls ({#2+1},{#1+.37})
                    and (#2,{#1+.63}) .. (#2,{#1+1});
    \draw[#3,preaction={draw=white,line width=4.1pt}]
          (#2,#1) .. controls (#2,{#1+.37})
                    and ({#2+1},{#1+.63}) .. ({#2+1},{#1+1});}
  \begin{scope}
    \node[above] at (0,0) {$k_0$};
    \node[above] at (1,0) {$R_z$};
    \node[above] at (2,0) {$k_1$};
    \braidrow{0}{1}{active}{flux}
    \braidrow{1}{1}{flux}{active}
    \braidrow{2}{0}{flux}{active}
    \braidrow{3}{0}{active}{flux}
    \node[right,font=\footnotesize] at (1.05,2) {$-z$};
    \node[below] at (0,4) {$k_0+2z$};
    \node[below] at (1,4) {$R_z$};
    \node[below] at (2,4) {$k_1+2z$};
  \end{scope}
  \begin{scope}[xshift=6.05cm]
    \node[above] at (0,0) {$k_1$};
    \node[above] at (1,0) {$k_2$};
    \node[above] at (2,0) {$E_y$};
    \braidrow{0}{1}{flux}{active}
    \braidrow{1}{0}{flux}{active}
    \braidrow{2}{0}{active}{flux}
    \braidrow{3}{1}{active}{flux}
    \node[below] at (0,4) {$k_1$};
    \node[below] at (1,4) {$k_2$};
    \node[below] at (2,4) {$\zeta_m^{y(k_1-k_2)}E_y$};
  \end{scope}
\end{tikzpicture}
\caption{The translation $\tau$ (left) and the electric winding (right),
read downwards. Thin strands are reflections labeled by their exponents.
In each crossing the strand entering from the left passes over the other.
The rotation sign reverses twice in $\tau$.}
\label{fig:braids}
\end{figure}

As in Figure~\ref{fig:braids}, make a positive double exchange of
$R$ with position $1$, then one of position $0$ with $R$. The second
uses the sign $-z$. The resulting braid $\tau$ restores $z$ and adds
$2z$ to both $k_0$ and $k_1$. On differences it acts by
\[
  \binom{u}{v}=\binom{k_1-k_2}{k_2-k_3}
  \ \longmapsto\ \binom{u+2z}{v}\pmod m .
\]

Let $\sigma_i$ be the positive exchange at positions $i,i+1$ for
$i=1,2$. It acts on exponents by $(k,k')\mapsto(2k-k',k)$.
Thus $\sigma_1$ sends $(u,v)$ to $(u,u+v)$ and $\sigma_2^{-1}$
sends $(u,v)$ to $(u+v,v)$. The braid $\alpha=\sigma_2^{-1}\sigma_1$,
with the rightmost factor acting first, has matrix
\[
  A=\begin{pmatrix}2&1\\1&1\end{pmatrix}.
\]
Thus $\alpha^j\tau\alpha^{-j}$ translates the column by $2z A^j e_1$,
where $e_1=(1,0)^{\mathsf t}$. To prescribe the first component, use
the weights $w_j=(A^j)_{11}$. The identity $A^2=3A-I$ gives
\[
  w_0=1,\qquad w_1=2,\qquad w_{j+2}=3w_{j+1}-w_j .
\]
By induction $2\le w_{j+1}/w_j<3$. Choose the largest $J$ with
$w_J\le m/32$. Descending greedy division gives
\[
  m/32=\sum_{j=0}^{J}d_j w_j,\qquad d_j\in\{0,1,2\}.
\]
Indeed the remainder before division by $w_j$ is less than $w_{j+1}$,
and $w_0=1$. Also $2^J\le m/32$, so $J\le a-6$.

Write the factors in order of increasing $j$ from left to right.
Cancellation of adjacent powers gives the word
\[
  W=\prod_{j=0}^J \alpha^j\tau^{d_j}\alpha^{-j}
   =\tau^{d_0}\biggl(\prod_{j=1}^J\alpha\tau^{d_j}\biggr)\alpha^{-J}.
\]
Each $\tau$ costs four crossings and each $\alpha^{\pm1}$ costs two,
so the second expression uses at most $8(J+1)+4J$ crossings.
The translations add. Initially $k_1=k_2$ on every term of the cups,
and hence after $W$ we have
\[
  u=2z\sum_{j=0}^{J}d_jw_j=zm/16\pmod m .
\]

By plain electric swaps place $E_y$ between positions $2$ and $3$.
The winding in Figure~\ref{fig:braids} uses four positive crossings.
Pass $E_y$ to the left across positions $2$ and $1$ in that order,
then back to the right with its own trivial grade acting. This leaves
the reflections unchanged. The action on the electric particle is
\[
  (r^{k_1}s)(r^{k_2}s)=r^u,\qquad
  \zeta_m^{yu}=\exp(i\pi yz/8).
\]
Reverse the electric placement, apply $W^{-1}$, and reverse the cup
placement. Since the phase is independent of all initial reflection
coordinates, this restores the cups even in superpositions of $y,z$.
Apart from placement, the braid uses at most $24J+20$ crossings.
Inverting the braid negates the angle, and fixed repetitions can reuse
the same cups.
\end{proof}

\subsection{Cost and classical control}\label{sec:controller}
For $a\ge6$ replace each $\pi/8$ coupling in
Section~\ref{sec:construction} by Lemma~\ref{lem:phase} and take
fixed powers for $\pi/4$ and $\pi/2$. At $a=5$ use the single
winding in \eqref{eq:winding}, and at $a=4$ the bounded construction
of Section~\ref{sec:reflections}. These replacements preserve the
maps on every record. In particular they do not introduce new
measurements.

For each of Hadamard and Toffoli the number of couplings,
measurements and auxiliary pairs is bounded independently of $a$.
Even with all probes retained, routing outside the braids of
Lemma~\ref{lem:phase} costs a bounded number of adjacent exchanges,
including the return of all output registers to their original
positions. The worst-case length is consequently $O(a)$.

For the long braids the controller generates
the weights by their recurrence and obtains each greedy digit by at
most two subtractions. This takes $O(a)$ additions, subtractions and
comparisons on $O(a)$-bit integers. The shortened word and its inverse
can be emitted in $O(a)$ steps from the digits. All remaining choices
use fixed circuits and finite tables of measurement outcomes, giving
a uniform bound of $O(a^2)$ bit operations per branch.
This establishes the upper bounds of Theorem~\ref{thm:cost}.

\section{A lower bound from one measurement record}\label{sec:lower}

Consider two $F_0$ cups with $m\ge8$. The middle pair has reduced
state $I/h^2$. By \eqref{eq:ff}, the outcome represented by
$d=m/4$, $q=0$ has rank two and hence probability $2/h^2$.
A single measurement can therefore produce the large difference
$\pm m/4$. We will select a record on which every reported reflection
difference and its associated Fourier index have small integer
lifts. The main point is to prove that this record has positive
probability.

It is essential here that the two orientations of a noncentral
difference belong to the same outcome. Expanding one
outcome of \eqref{eq:ff} introduces a choice of summand and a common
Fourier shift, with a linear phase in the shift. Once the signs
and the individual terms are fixed, each exchange or projection acts
on surviving reflection coordinates by an integral affine map
modulo $h$. The only coordinate-dependent electric phase is
$\zeta_m^{-kz}=\zeta_m^{-cz}\zeta_h^{-zx}$.

We will find a nonzero amplitude whose negative cannot be obtained
by varying the signs while keeping the reflection coordinates fixed.
Both target gates force such an opposite amplitude on suitable
inputs.

For a prefix $\tau$ of a computation, write $\alpha_\tau(\sigma,x)$
for a coefficient of the unnormalized state in the tensor basis of
Section~\ref{sec:charges}. Here $\sigma$ lists the signs of all $E$
and $R$ particles and $x$ lists the reflection coordinates, each in
the order prescribed by the particle list at $\tau$.

\begin{proposition}\label{prop:record}
Let a protocol use at most $N$ operations on every branch, and set
$n=N+1$. Suppose $h>2^{26n}$. Let the initial state be a nonzero
vector in the protocol's input space, supported on electric particles
and having nonnegative rational coefficients up to a common scalar.
There is a terminal record $\tau$ and a basis index $(\sigma_*,x_*)$
such that
\[
  \sum_\sigma w_\sigma\alpha_\tau(\sigma,x_*)\ne 0
  \qquad\text{whenever}\qquad
  w_\sigma\in\Q_{\ge0},\quad w_{\sigma_*}>0 .
\]
In particular $\alpha_\tau(\sigma_*,x_*)\ne0$.
\end{proposition}

\begin{corollary}\label{cor:lower}
For $U=H$ and $U=\mathrm{Tof}$ one has
$\ell_U(a)\ge (a-2)/26-1$.
\end{corollary}

\begin{proof}
Use the electric register basis of Section~\ref{sec:construction}.
In this notation the two states
\[
  \chi_b=\frac{\ket{0_L}+(-1)^b\ket{1_L}}{\sqrt2}
        =\frac1{\sqrt2}\sum_{u\oplus v=b}\ket{u,v}
\]
have disjoint supports. We write the gates also for their induced
actions on the code. The following inputs meet the hypothesis of
Proposition~\ref{prop:record}, and their desired outputs are
\[
 \begin{aligned}
 H\chi_1
   &=\ket{1_L}=\frac12\sum_{u,v}(-1)^{u+v}\ket{u,v},\\
 \mathrm{Tof}(\chi_0\otimes\chi_0\otimes\chi_1)
   &=\frac12\sum_{b,c}(-1)^{bc}\chi_b\otimes\chi_c\otimes\chi_1 .
 \end{aligned}
\]
Indeed, the logical bit flip $X_L$ negates
$\chi_1$. Toffoli thus inserts the sign $(-1)^{ij}$ on control bits
$i,j$. The coefficient on $\chi_b\otimes\chi_c$ is therefore
$\frac14\sum_{i,j}(-1)^{ij+bi+cj}=(-1)^{bc}/2$.

For either output, the negative of every nonzero coefficient in the
electric sign basis also occurs. This assertion concerns the values
of the coefficients, irrespective of their multiplicities.
Suppose the gate is implemented with at most $N$ operations per
branch and $h>2^{26(N+1)}$. Take the terminal record and nonzero
coefficient from Proposition~\ref{prop:record}. By \eqref{eq:terminal},
fixing the ancillary indices multiplies every data coefficient by
the same scalar. We can therefore negate the selected coefficient by
changing just the data signs. This leaves $x_*$ unchanged since all
data particles are electric. Giving the two sign strings weight one
and all others weight zero contradicts the proposition.
Hence $2^{a-2}=h\le 2^{26(N+1)}$.
\end{proof}

In proving Proposition~\ref{prop:record} we distinguish a measurement
record from a history in the expansion of the state. A record
specifies the observed simple labels. A history also specifies
basis indices and individual terms of projectors. For a fixed record
we must sum amplitudes over all histories ending at each basis
vector before taking absolute squares. Even a single projector
in \eqref{eq:ff} can introduce $h$ shifts, so the number of histories
cannot be bounded in terms of the protocol length alone.

We will track a phase $\zeta_h^{p^{\mathsf t}x}$ along one history.
Shifting coordinates $i,j$ together by $\ell$ changes the exponent
by $(p_i+p_j)\ell$. Choosing $q=p_i+p_j$ in \eqref{eq:ff} will
therefore make the phases telescope for a whole family of histories
with a common endpoint. First we give the arithmetic argument that
prevents the other families from cancelling this contribution.

\subsection{An arithmetic lemma}
On expanding a product of projectors, we will group terms so that
the remaining variables are reflection coordinates and common shifts.
They satisfy linear congruences. For an integral matrix $A$ with
$\nu$ columns and integral data $b,\lambda,\beta$, write
\begin{equation}\label{eq:sum}
  S(A,b,\lambda,\beta)=
  \zeta_m^\beta
  \sum_{\substack{y\in(\Z/h\Z)^\nu\\Ay\equiv b\pmod h}}
        \zeta_h^{\lambda^{\mathsf t}y}.
\end{equation}
A nonzero sum of this form is a positive integer times one root of
unity. We need to control the exponent of that root even when
individual solutions of the congruences have large coordinates.

\begin{lemma}[Noncancellation]\label{lem:sum}
Let $N$ be a nonnegative integer, $n=N+1$, and $m=2h$, where
$h>2^{26n}$ is a power of two.
Consider sums \eqref{eq:sum} in which $\nu\le3N$, the Euclidean
norm of each row of $A$ is at most $3$, and
\[
  \|b\|_\infty\le 4^n,\qquad
  \max\{\|\lambda\|_\infty,|\beta|\}\le 8^n.
\]
Any finite positive rational linear combination of these sums is nonzero
if at least one of its summands is nonzero.
\end{lemma}

\begin{proof}
Fix a nonzero sum. The solutions of $Ay\equiv b\pmod h$ form a coset of
the kernel of $A$ over $\Z/h\Z$. Translation by any kernel element
preserves the sum, so the character $y\mapsto\zeta_h^{\lambda^{\mathsf t} y}$ is trivial
on the kernel. The sum therefore equals the kernel size times
$\zeta_m^\beta\zeta_h^{\lambda^{\mathsf t} y}$ for any one solution $y$.

We construct a solution $y^\circ=p/D$ of $Ay^\circ=b$ over $\Q$ with
\[
  p\in\Z^\nu,\qquad D>0\ \text{odd},\qquad
  \max\{D,\|p\|_\infty\}\le 2^{9n}.
\]
Hadamard's determinant inequality bounds every minor of $A$ in absolute
value by $3^{3N}$. Expanding along $b$ bounds every minor of $[A\mid b]$
containing that column by
\[
  (3N+1)4^n3^{3N}\le 2^{9n}<h.
\]
Here $3N+1\le4^N$ and $3^3<2^5$. Let $\rho$ be the rank of $A$
over $\Q$. Lift a modular solution to
$y_0\in\Z^\nu$ and write $b=Ay_0+hw$ with $w$ integral. Substituting this
expression in any augmented minor of order $\rho+1$ shows that $h$
divides the minor. Indeed, expanding in the replaced column gives
a multiple of $h$ and determinants with $\rho+1$ columns of $A$,
each zero by rank.
The bound forces these minors to vanish over $\Z$. Thus $[A\mid b]$
has rank $\rho$. If $\rho=0$, take $p=0$ and $D=1$.

For $\rho>0$ choose a nonzero minor $\Delta=\det A_{I,J}$ of order
$\rho$ with least $2$-adic valuation $v$ among all such minors. Set the
coordinates outside $J$ to zero and solve $A_{I,J}y^\circ_J=b_I$.
The chosen rows span the row space of $[A\mid b]$, so this solves all
the equations. Substituting $b=Ay_0+hw$ in each Cramer numerator
expresses it as an integral combination of minors of order $\rho$ of
$A$ plus a multiple of $h$. All these terms are divisible by $2^v$,
by minimality of $v$ and because $2^v\le|\Delta|<h$ implies
$2^v\mid h$. Dividing the
numerators and $\Delta$ by $2^v$ and adjusting their common sign gives
the required odd denominator and bounds.

Reducing $p/D$ modulo $h$ now supplies a solution in the sum.
As $\zeta_h=\zeta_m^2$ and $D$ is invertible modulo $m$, the phase of
the sum is $\zeta_m^e$ with $e\equiv uD^{-1}\pmod m$, where
\[
  u=\beta D+2\lambda^{\mathsf t} p,\qquad
  |u|\le (1+6N)8^n 2^{9n}\le 2^{15n}.
\]
The last inequality uses $1+6N\le8^N$. If two such exponents
differed by $h$ modulo $m$, oddness of both denominators would give
\[
  u_1D_2-u_2D_1\equiv hD_1D_2\equiv h\pmod{2h}.
\]
The left side has absolute value at most $2^{24n+1}<h$, a contradiction.

Finally, $X^h+1$ is irreducible over $\Q$ because $(X+1)^h+1$ is
Eisenstein at $2$. Hence $1,\zeta_m,\ldots,\zeta_m^{h-1}$ are linearly
independent over $\Q$. On reducing exponents by
$\zeta_m^{j+h}=-\zeta_m^j$, cancellation in a positive rational
combination would require a pair of opposite roots. We have excluded
every such pair, with no restriction on the number of sums.
\end{proof}

\subsection{Selection of the record}

\begin{proof}[Proof of Proposition~\ref{prop:record}]
We build a record step by step and follow one term in the basis
expansion as a reference history. The controller sees only the
reported labels. We prove the assertion for every selected prefix,
so we can continue at every nonterminal node we reach.

\smallskip
\noindent\emph{Local transitions.}
Call a crossing or a single term of a projector other than
\eqref{eq:ff} an ordinary step. For fixed incoming signs and a
surviving term, the touched reflection coordinates and the phase
apart from a rational coefficient have the form
\[
 x'\equiv Tx+u\pmod h,\qquad
 \zeta_m^{\beta_0}\zeta_h^{B^{\mathsf t} x}.
\]
Here $x,x'$ are local columns, and $T,u,B,\beta_0$ are integral.
For example, on the incoming pair $F_c,F_{c'}$ the positive and
negative crossings act respectively by
\[
 (x,y)\longmapsto (2x-y+c-c',x),\qquad
 (x,y)\longmapsto (y,2y-x+c'-c).
\]
With just one reflection the coordinate is unchanged or translated
by $\pm1$. A rotation flux of sign $w$ acting on an electric sign $z$
contributes $\zeta_m^{\pm wz}$, and a reflection contributes
$\zeta_m^{-cz}\zeta_h^{-zx}$ by \eqref{eq:mk}. All other changes of
signs and permutations are phase free. Thus $T$ is unimodular,
the sum of absolute values in each row and column of $T$ and
$T^{-1}$ is at most $3$, and $|\beta_0|,\|u\|_\infty,\|B\|_\infty\le1$.
The outgoing signs are independent of the reflection
coordinates.

\smallskip
\noindent\emph{Choice of the record.}
Start with any supported input string. For a cup of species $E$ or
$R$ choose one pair of opposite signs. For a reflection cup choose
both coordinates zero. Maintain integer lifts $x_i$ of the reference
coordinates and integers $p_i$ on the same wires, with $p_i=0$ at
creation. We choose $p$ so that the exponent acquired along an
ordinary step is the change in $p^{\mathsf t}x$ up to a constant.
For this purpose use the integer updates
\[
 x'=Tx+u,\qquad p'=(T^{-1})^{\mathsf t}(p+B)
\]
and leave untouched wires unchanged.

For $E,E$ or $R,R$ choose the sector containing the current signs.
On opposite signs choose the positive simultaneous flip eigenvalue
and follow the identity term. For $E,R$ choose the product of the
signs. Its projector has entries zero or one on the diagonal, even
for a negative product. For one reflection paired with $E$ or $R$
choose the positive eigenvalue of $\rho(g)$ and follow the identity
term. For two reflections at $i,j$ form the integers
\[
 d=c_i-c_j+2(x_i-x_j),\qquad q=p_i+p_j .
\]
Choose the outcome in \eqref{eq:ff} containing $D_dS_q$, reducing
$d,q$ modulo $m,h$. Follow its term with $\ell=0$ in the reference
history and leave $p_i,p_j$ unchanged.

Let $M_t$ be the largest absolute value of any lift $x_i$ or $p_i$
after $t$ operations, with value zero for the empty list. The updates
give $M_0=0$ and $M_{t+1}\le 3M_t+3$, whence $M_t\le 4^t-1$.
In particular $|d|,|q|\le 4^n$ throughout. Under our hypothesis on
$h$, a self-inverse index along this history can only be zero.

\smallskip
\noindent\emph{One nonzero contribution.}
Fix a selected prefix $\tau$ and its reference endpoint
$(\sigma_*,x_*)$. Expand $\alpha_\tau(\sigma,x_*)$ for any $\sigma$.
Group histories by their initial and cup signs, the terms of all
ordinary projectors, and the summand $D_{d'}S_{q'}$ used at each
two-reflection measurement. For noncentral $d$ the alternatives
are $(d,q)$ and $(-d,-q)$, with the two signs linked. All groups
use the same operations because the record is fixed. Within a group we sum
over all compatible initial reflection coordinates and Fourier shifts.

Remove the common scalar of the input and all cup normalizations.
Each surviving history then has a positive rational weight times its
phase, with the weight constant within its group. Indeed, every
two-term flip projector we selected has a plus sign, and each Fourier
shift contributes the positive factor $1/h$ besides its phase.

Consider the group containing the reference history at $\sigma_*$.
The same $p_i$ apply throughout this group, since the updates depend
only on the fixed choices. At an ordinary step,
\[
 B^{\mathsf t} x\equiv (p')^{\mathsf t} x'-p^{\mathsf t} x-(p')^{\mathsf t} u\pmod h.
\]
At a common shift $\ell$ the $p_i$ stay unchanged and the Fourier
exponent is $q\ell=p^{\mathsf t}(x'-x)$ modulo $h$ by our choice of $q$.
Summing over the steps cancels all interior terms. Each new reflection
starts with $p_i=0$, the final coordinates are fixed, and all offsets
$(p')^{\mathsf t} u$ and constant exponents $\beta_0$ are fixed. Thus every
history in this group has the same phase. The reference history
itself satisfies all the constraints, so the group's contribution
is nonzero.

\smallskip
\noindent\emph{The other contributions.}
For any group, introduce a variable for each reflection coordinate
at creation and a fresh one each time an operation touches that
wire. Use the same variable while the wire is idle. Include one
variable for each Fourier shift. The resulting column
$y\in(\Z/h\Z)^\nu$ has $\nu\le3N$, since a step adds at most two
coordinate variables and one shift.

Write $Ay\equiv b\pmod h$ for the following system. A reflection
cup imposes equality of its two coordinates. Ordinary steps impose
$x'-Tx\equiv u$. For a summand $D_{d'}S_{q'}$ impose
\[
 \begin{aligned}
 x_i-x_j&\equiv (d'-c_i+c_j)/2,\\
 x_i'&\equiv x_i+\ell,\qquad x_j'\equiv x_j+\ell
 \end{aligned}
 \qquad\pmod h .
\]
We use the selected integer lifts or their negatives. The division
by two is exact on integers of the required parity, since the
original difference is specified modulo $2h$. Finally impose the
reference endpoint $x_*$. Once inconsistent sign choices are
discarded, the solutions correspond bijectively to the histories
in the group.

Apart from its positive rational weight, this group contributes
$S(A,b,\lambda,\beta)$ from \eqref{eq:sum}. Here $\beta$ adds the
constant exponents $\beta_0$ and $\lambda^{\mathsf t}y$ adds the
linear terms $B^{\mathsf t}x$ and $q'\ell$. Each $q'$ is fixed by
the record and the choice of summand. In particular, none of these
terms is a product of two unknowns.

The matrix $A$ has at most $3N$ transition and creation
rows and at most $2N$ endpoint rows. Each row has Euclidean norm
at most $3$, including the rows for a crossing of two reflections.
The lift bounds give $\|b\|_\infty\le4^n$. Each shift has a single
coefficient $q'$ of magnitude at most $4^n$, and the ordinary
steps contribute at most $N$ in absolute value to any coefficient.
Thus $\|\lambda\|_\infty,|\beta|\le8^n$.

Lemma~\ref{lem:sum} now applies to the sums \eqref{eq:sum} for
all final sign strings together. For $w_{\sigma_*}>0$ the weighted
sum in the proposition includes the nonzero reference group with
positive weight, so it cannot vanish. In particular the prefix has
positive probability. Applying this argument after each proposed
outcome gives a possible terminal record in at most $N$ operations.
\end{proof}

\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:cost}]
Corollary~\ref{cor:lower} and the constructions of
Section~\ref{sec:short} give matching bounds of order $a$ for
each gate. Propositions~\ref{prop:eight-toffoli}
and~\ref{prop:eight-hadamard} settle the case $a=3$.
\end{proof}

The order-$32$ example answers the question of Galindo, Rowell and
Wang using a single winding for the basic $\pi/8$ coupling. As the
group grows, the braid of Section~\ref{sec:short} keeps the cost
logarithmic in the group order. The matching lower bound for the
two logical gates depends on exact success on every possible
record. The record selected in Proposition~\ref{prop:record} may
have very small probability. Our argument therefore gives no
corresponding bound on expected cost or on the cost of a protocol
allowed to declare failure.

\appendix

\section{Computing the exact minima}\label{sec:search}

The constructions give a finite search for the integer minima.
For $U=\mathrm{Tof}$ and $a=3$ the answer is infinite by
Section~\ref{sec:eight}. In all other cases let $B=B_U(a)=O(a)$ be a
computable upper bound on the length obtained by expanding the
protocols of Sections~\ref{sec:construction}--\ref{sec:short}.
For instance, place each cup at the indicated gap, route each electric
wire by successive plain swaps and reverse the route after use. Count
all operations, including these exchanges, and take the maximum over
the branches.

For $k\in\{1,3\}$ logical qubits let $d=2^k$, let $\iota$ be the encoding
isometry, and put $J=\iota U$. A node of the protocol determines an ordered
particle list $\mathcal P$ and an unnormalized map $F$ from $\C^d$
to the corresponding tensor product. Initially these are $\mathcal P_0$ and $\iota$.

Define $b_0(\mathcal P,F)$ to be the Boolean terminal test.
The zero map passes. For $F\ne 0$ try each designation of $k$ disjoint
ordered four-tuples of electric particles, with index order $\Pi$
as in \eqref{eq:terminal}. To require the original blocks as outputs,
restrict this test to that designation. A contiguous-block convention
similarly restricts the test to consecutive four-tuples.

For the standard basis $(e_i)_{i=1}^d$ form the ancillary vector
\[
  w=\frac1d\sum_{i=1}^d(\bra{Je_i}\otimes I)\Pi F e_i.
\]
Accept if some designation satisfies $\Pi F e_i=Je_i\otimes w$ for
every $i$, with $w$ of grade $1$ and fixed by $r,s$. Indeed, contracting
the required terminal factorization with $J$ recovers $w$ since $J$
is an isometry. Conversely, for a passing designation with $F\ne 0$,
normalizing $w$ supplies the unit ancillary vector and its norm gives
the common scalar.

Let $A$ range over the two senses of exchange at each adjacent slot,
each allowed cup at each gap, and the charge test at each adjacent slot.
Write $A_z$ for its map at the full outcome $z$, using a single outcome
for a cup or an exchange. The new particle list $\mathcal P_A$ is
independent of $z$. Set
\[
  b_{j+1}(\mathcal P,F)=b_0(\mathcal P,F)\ \lor\,
    \bigvee_A\bigwedge_z b_j(\mathcal P_A,A_zF).
\]
By induction, $b_j$ tests for a successful continuation of length at
most $j$. The first operation must succeed for all its outcomes, and
the continuation may depend on the outcome. A child with $A_zF=0$
never occurs. If a tree must include such children, copy the continuation
of a nonzero sibling, which exists at a nonzero node by completeness.
The particle lists agree and all copied leaves have scalar zero.
Reading truth values as integers, we obtain
\[
  \ell_U(a)=\sum_{j=0}^{B-1}\bigl(1-b_j(\mathcal P_0,\iota)\bigr),
\]
since the first feasible depth is at most $B$ and all greater depths
are feasible.

This search takes at most $2^{O(a^2)}$ bit operations. There are at most
$4k+2B$ strands, hence $O(B+1)$ choices of a move and $O(m^2)$ outcomes
per move by Sections~\ref{sec:charges} and~\ref{sec:reflections}.
Since $B=O(a)$, the recursion visits at most $2^{O(a^2)}$ nodes.

At each node the ambient dimension is at most
$D=m^{4k+2B}=2^{O(a^2)}$. There are only polynomially many output
designations in $B+1$ since $k$ is fixed.

All entries lie in $\Q(\zeta_q)$ with $q=\max\{m,8\}$, since
$\sqrt2=\zeta_8+\zeta_8^{-1}$ and $h$ is a power of two. In the power
basis, reduction uses only $\zeta_q^{q/2}=-1$, so the sum of absolute
coefficients is submultiplicative. After clearing a common power of two
of $O(a)$ bits per elementary matrix, this sum for each entry is at most
$2^{O(a)}$ by the explicit formulas. Each matrix multiplication along
a branch thus increases the bound on the logarithm of the coefficient
sum by at most $\log_2 D+O(a)$. After $O(a)$ steps, denominators and
individual coefficients have polynomial bit length. The terminal
contractions and vacuum tests obey the same bounds. Even dense
arithmetic therefore gives the stated time bound. The controller for
the linear-length construction does not require this search.

\end{document}